\documentclass[11pt,a4paper]{article}
\usepackage[top=25mm,bottom=24mm,headheight=23pt,headsep=21pt,footskip=32pt,left=26mm,right=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{graphicx,lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,xcolor}
\definecolor{ink}{HTML}{152838}
\definecolor{sea}{HTML}{005576}
\definecolor{soft}{HTML}{ECF3F7}
\definecolor{muted}{HTML}{496171}
\usepackage{fancyhdr,tikz,hyperref}
\hypersetup{colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,
  pdftitle={All cuts at once: Asymptotic partition rank and simultaneous quantum smoothing},
  pdfauthor={Sayed Barez},pdfsubject={Tensor powers, crossing bipartitions and quantum information},
  pdfkeywords={partition rank, tensor powers, Schur-Weyl duality, quantum smoothing}}
\newcommand{\runningtopic}{Tensor powers}
\renewcommand{\headrule}{\hbox to\headwidth{\color{sea}\rule{26pt}{1.1pt}%
    \color{muted!35}\leaders\hrule height 0.35pt\hfill}}

\fancypagestyle{first}{\fancyhf{}%
  \renewcommand{\headrule}{}\fancyfoot[C]{\small\sffamily\color{muted}\thepage}}
\newcommand{\heading}[2]{\clearpage\phantomsection\pdfbookmark[1]{#1. #2}{sec#1}%
  \hypertarget{section#1}{}{\sffamily\bfseries\color{sea}\large #1\hspace{.65em}}%
  {\sffamily\bfseries\color{ink}\LARGE #2}\par\vspace{3pt}}
\newcommand{\lead}[1]{\par\smallskip{\color{sea}\sffamily\bfseries #1}\par\nobreak}
\newcommand{\panel}[1]{\par\smallskip\begingroup\setlength{\fboxsep}{10pt}%
  \colorbox{soft}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}%
    \color{ink}#1\end{minipage}}\endgroup\par\smallskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\pow}[1]{^{\boxtimes #1}}
\newcommand{\PR}{\operatorname{PR}}
\newcommand{\GR}{\operatorname{GR}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Ent}{\mathrm H}
\newcommand{\Prob}{\mathbb P}
\newcommand{\mc}{\mathcal C}
\newcommand{\cL}{\mathcal L}
\newcommand{\cK}{\mathcal K}
\newcommand{\hi}{\mathsf Q}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\dd}{\mathrm d}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\fin}{\hfill$\square$}
\newcommand{\paperref}[1]{\hyperlink{#1}{[#1]}}

\begin{document}
\color{ink}
\setlength{\abovedisplayskip}{7pt}\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{4pt}
\thispagestyle{first}
\pdfbookmark[0]{All cuts at once}{overview}
{\color{sea}\rule{\linewidth}{1pt}\par}
\vspace{6pt}
{\sffamily\bfseries\fontsize{29}{33}\selectfont All cuts at once\par}
{\sffamily\fontsize{15}{19}\selectfont\color{sea}Asymptotic partition rank and simultaneous quantum smoothing\par}
\medskip
{\sffamily\large Sayed Barez\par}
\medskip
\lead{Abstract}
For every finite tensor $T$ over a field of characteristic zero, we prove that $\operatorname{PR}(T^{\boxtimes n})^{1/n}$ converges as $n\to\infty$. The limit is invariant under field extension and agrees with the corresponding limits for geometric rank and border partition rank. We express its logarithm as the supremum of finite linear-algebra tests. Over $\mathbb C$, one orthogonal projection controls the best Frobenius approximation by tensors of bounded partition rank, up to polynomial changes in rank and a vanishing relative loss in error. The proof uses adaptive Gaussian contractions to eliminate arbitrary summands across crossing bipartitions. For a unit tensor the fixed-error logarithmic rate is the minimum cut entropy. We determine the success exponent below this rate, the rank required at exponentially small error and the Gaussian correction at fixed error. The same Gaussian law gives the limiting optimal fidelity for imposing a common min-entropy bound on all nonempty marginals of a mixed state. We also give a convex representation for tensor polynomials and a finite-dimensional test for universal homogeneous inequalities.

\lead{Why all cuts matter}
In a single decomposition of a four-party tensor, three summands can factor across $12|34$, $13|24$ and $14|23$, respectively. The symmetry projections for these cuts need not commute. Moreover, large summands can cancel almost completely. The construction below uses the intersection of the high-entropy spaces for all cuts and estimates the distance to its orthogonal complement.

\panel{\textbf{The finite comparison for exact powers.}
Let $\boxtimes$ group corresponding legs and take $T\ne0$. The tests $b_n(T)$ in \eqref{bn} satisfy
\[
 \left|\log\PR(T\pow n)-n b_n(T)\right|\le C\log(n+1),
 \qquad
 \lim_{n\to\infty}\PR(T\pow n)^{1/n}=\exp\!\left(\sup_{m\ge1} b_m(T)\right).
\]
The constant $C$ depends only on the leg dimensions.}

\lead{A four-party consequence}
Put identical entangled pairs with nonuniform positive Schmidt probabilities on the edges of a four-cycle. If each pair has entropy $a$, then at rank $\exp(2na+o(\sqrt n))$ the optimal squared error tends to $1/8$. Removing either crossing cut that separates adjacent pairs changes this value. \hyperlink{section18}{Section~18} derives it from the two smallest of four independent Gaussian variables.
\clearpage\renewcommand{\runningtopic}{Exact powers}
\heading{1}{Partition rank and its growth rate}
Write $[k]=\{1,\ldots,k\}$, $k\ge2$, and fix leg dimensions $d_i\ge1$. Let $K$ have characteristic zero, $V_i=K^{d_i}$ and $V_A=\bigotimes_{i\in A}V_i$. We orient each nontrivial cut by its side avoiding the last leg, so the cut index set is $\mc=\{A:\varnothing\ne A\subseteq[k-1]\}$. For $T\in\bigotimes_i V_i$ put
\[
 \PR_K(T)=\min_{T=\sum_{A\in\mc}X_A}\sum_{A\in\mc}\rank (X_A)_{A|A^c}.
\]
Here the matrix has rows indexed by $A$ and columns by its complement. The symbol $\boxtimes$ groups corresponding legs. All logarithms are natural.

Christandl, Vrana and Zuiddam \paperref{CVZ}, Section~5.2, pose the limit question for multi-slice rank, their term for partition rank. Neither submultiplicativity nor supermultiplicativity holds in general \paperref{CVZ}, Example~5.2. They prove the slice-rank limit over $\C$ and upper bounds for multi-slice rank. Barez \paperref{B} gives the weighted slice-rank limit over arbitrary fields. For three legs partition rank equals slice rank. Starting with four, an admissible summand can split the legs into two groups of size at least two. Botero et al.\ \paperref{BCFLN} describe the obstacles to identifying general cut functionals with their one-copy entropy counterparts.

\lead{A finite test over the rationals}
For $n\ge1$ put $\mathcal H_i=V_i^{\otimes n}$, $\mathcal H_A=\bigotimes_{i\in A}\mathcal H_i$. A word $w$ of length $n$ over the coordinate alphabet of $V_A$ has coordinate tensor $e_w$ and frequency vector $\mu_w$, and $\Ent(p)=-\sum_j p_j\log p_j$ with $0\log0=0$. Define
\begin{align}
 L_A(s)&=\Span\{G^{\otimes n}e_w:\ G\in\operatorname{End}(V_A),\ n\Ent(\mu_w)<s\},\label{low}\\
 \cL_n(s)&=\sum_{A\in\mc}L_A(s)\otimes\mathcal H_{A^c},\qquad
 b_n(T)=\tfrac1n\max\{s:T\pow n\notin\cL_n(s)\}.\label{bn}
\end{align}
The span can equally be taken over the coefficient vectors of these polynomials in the entries of $G$, by interpolation over an infinite field. Those vectors are integral. The maximum exists for nonzero $T$ by strict inequality in \eqref{low} and the finite number of possible types. It is nonnegative and at most $n\log(\prod_i d_i)$ before division by $n$.

\panel{\textbf{Theorem 1 \enspace Exact powers.}
For every $T\ne0$ over a field $K$ of characteristic zero and every $n\ge1$,
\[
 \left|\log\PR_K(T\pow n)-n b_n(T)\right|\le C\log(n+1)
\]
with $C$ depending only on the format. The limit
\[
 g(T)=\widetilde{\PR}(T)=\lim_{n\to\infty}\PR_K(T\pow n)^{1/n}
   =\exp\!\left(\sup_{n\ge1} b_n(T)\right)
\]
is invariant under field extension. Geometric rank and border partition rank have the same limiting root. Set $g(0)=0$. For tensors of the same order, with possibly different formats, $g(T\boxtimes S)\ge g(T)g(S)$. In each fixed format the sublevel sets of $g$ are Zariski closed and defined over $\Q$.}

\lead{Organization}
\hyperlink{section2}{Sections 2--9} prove Theorems 1 and 2. \hyperlink{section10}{Sections 10--12} determine the approximation exponents. \hyperlink{section13}{Sections 13--18} give the fluctuation and smoothing laws. \hyperlink{section19}{Section 19} computes the finite tests. \hyperlink{section20}{Sections 20--21} treat tensor polynomials.

\clearpage\renewcommand{\runningtopic}{The finite comparison}
\heading{2}{The finite comparison}
Work over $\C$ with standard inner products. Write $\|\cdot\|$ for the Hilbert or Frobenius norm and $\|\cdot\|_{\op}$ for the operator norm. Let $\Pi_n(s)$ be orthogonal projection onto $\cK_n(s)=\cL_n(s)^\perp$. Set
\[
 d_n(X,s)=\|\Pi_n(s)X\|,\qquad
 e_r(X)=\inf_{\PR(Y)\le r}\|X-Y\|.
\]
We will also use $d_n(s)=d_n(T\pow n,s)$ when $T$ is fixed. Theorem~2 applies to every vector $X$ invariant under simultaneous permutations of the $n$ positions on all legs, including every grouped power.

\panel{\textbf{Theorem 2 \enspace Symmetric approximation.} There is $C$ depending only on the format such that, for every sufficiently large $n$ and every integer $r\ge1$,
\begin{equation}\label{comparison}
 \left(1-\frac1n\right)d_n(X,\log r+C\log(n+1))
 \ \le\ e_r(X)\ \le\
 d_n(X,\log r-C\log(n+1)).
\end{equation}
The lower estimate applies without any bound on the norms of the individual summands of an approximant.}

\lead{Upper bound by counting words}
For $m=\dim V_A$, there are at most $(n+1)^m$ types and at most $\exp(n\Ent(\mu))$ words per type. For one word, the span in \eqref{low} has dimension at most $(n+1)^{m^2}$ by counting monomials. Thus $\dim L_A(s)\le (n+1)^{m+m^2}e^s$. Every vector in $\cL_n(s)$ has partition rank at most $\sum_A\dim L_A(s)$. Use $Y=(I-\Pi_n(s))X$. This argument works over every characteristic-zero field when only membership is needed.

\lead{How the lower bound handles cancellation}
Project $X$ off the sum of low spaces with staggered cutoffs on nested sets. When this projection is nonzero, let $W$ be its normalization. If $X=Y+E$ and $\PR(Y)\le r$, then $W$ is a linear combination of terms from those low spaces, the arbitrary rank decomposition of $Y$, and $E$ divided by the projection norm. We evaluate on a random product of covectors chosen to kill the first two kinds of terms exactly. We show that this evaluation retains nearly the entire mean square of $W$. It cannot increase the mean square of the fixed error $E$. The comparison follows.

The proof uses the density estimates on every nonempty subcut of each cut. A restricted family can omit these subcuts. See \paperref{ZRL} for sharp phenomena with restricted cuts.

\lead{Polynomial changes in the rank budget}
The two thresholds in \eqref{comparison} differ from $\log r$ by $C\log(n+1)$, which multiplies or divides the rank budget by $(n+1)^C$. The relative factor $1-1/n$ remains informative at exponentially small distances. In particular the lower bound survives limits of decompositions with divergent coefficients.

\heading{3}{The low spaces and their complements}
We recall the necessary representation theory \paperref{Fu}. On $(\C^m)^{\otimes n}$ a shape $\lambda$ is a partition of $n$ with at most $m$ rows, padded by zeros. The corresponding isotypic space is the sum of all copies of the Specht representation $[\lambda]$ under permutations of positions. Let $P_\lambda$ be its orthogonal projector and $f^\lambda=\dim[\lambda]$.

\lead{Lemma 3.1 \enspace Entropy and dimension}
The space in \eqref{low} is the image of the central projector $\sum_{n\Ent(\lambda/n)<s}P_\lambda$. For fixed $m$, writing $P$ for a polynomial in $n$ depending only on $m$,
\[
 P^{-1}e^{n\Ent(\lambda/n)}\le f^\lambda
 \le\rank P_\lambda\le P e^{n\Ent(\lambda/n)}.
\]
Indeed, by Schur--Weyl duality and Young's rule, a content space of sorted counts $\nu$ contains only shapes dominating $\nu$, and includes a copy of $[\nu]$ itself. Dominance means that every leading partial sum is at least as large. Entropy decreases under dominance. The span generated by words of content $\lambda$ and all $G^{\otimes n}$ contains the entire $\lambda$-isotypic space, since the multiplicity space is irreducible for $\GL_m$. This proves the first statement. For the second, the hook formula gives
\[
 f^\lambda=n!\frac{\prod_{i<j}(\lambda_i-\lambda_j+j-i)}
                         {\prod_i(\lambda_i+m-i)!}.
\]
This differs from $n!/\prod_i\lambda_i!$ by polynomial factors. The multiplicity is polynomial by the Weyl dimension formula. Apply the multinomial estimates. \fin

\lead{Removing redundancy from nested sets}
For real cutoffs $s_A$ write $L_A=L_A(s_A)$. Define
\begin{equation}\label{trimming}
 U_A=L_A\cap\left(\sum_{\varnothing\ne C\subsetneq A}
                        L_C\otimes\mathcal H_{A\setminus C}\right)^\perp .
\end{equation}
The projector onto $L_A$ commutes with each embedded projector for $C\subsetneq A$. Indeed the latter commutes with the simultaneous permutation action on $A$, and the former belongs to its group algebra. Thus the proper-subset sum and its orthogonal complement are preserved by the $L_A$ projector. Induction on $|A|$ shows
\[
 \sum_A L_A\otimes\mathcal H_{A^c}=\sum_A U_A\otimes\mathcal H_{A^c}.
\]
Each $U_A$ is invariant under simultaneous permutations on $A$. No commutation is assumed for two crossing sets.

We use the same letter $U_A$ for an isometry whose columns form an orthonormal basis of this space. Its column index is an extra leg, never included in an ordinary cut. Write $h_A=\dim U_A$. For an array $Z$, the notation $\rho_C(Z)$ means the $C$-row flattening times its adjoint, so $\Tr\rho_C(Z)=\|Z\|^2$ irrespective of its normalization.

\heading{4}{A hierarchy of cutoffs}
We separate the thresholds of nested sets by multiples of $\log(n+1)$. These gaps bound overlaps after contraction and leave room for the equations imposed by the approximating tensor.

\lead{Scales}
Fix the rank allowance $r\ge1$ and a parameter $L\ge2$. In the application $L=(n+1)^a$ for a sufficiently large constant $a$. In Sections 4--7 set
\[
 R_A=rL^{4^{k-|A|}},\qquad s_A=\log R_A,\qquad R_*=\min_A R_A=rL^4 .
\]
For nonempty $C\subsetneq B$ we have $R_B/R_C\le L^{-3}$. If also $C\subsetneq A$, then
\begin{equation}\label{scales}
                    R_B R_A/R_C\le r/L^2.
\end{equation}
Indeed $4^{k-|C|}$ is at least four times each exponent for $A$ and $B$. A symbol $P$ below may increase from one estimate to the next. It denotes a polynomial bound in $n+1$ with constants and powers independent of $r,L,a$ and of the input. Only a bounded number of additions and multiplications of these bounds will occur, depending on $k$.

Let $\Pi$ project onto the orthogonal complement of $\sum_A U_A\otimes\mathcal H_{A^c}$. Suppose $X$ is invariant as in Theorem 2, $d=\|\Pi X\|>0$, and put $W=\Pi X/d$. Both $W$ and $X$ are invariant because the subspace and its complement are invariant.

\lead{Lemma 4.1 \enspace Density estimates}
For every $C\in\mc$ and, in the last estimate, every $\varnothing\ne C\subsetneq A$,
\begin{equation}\label{density}
 \|\rho_C(W)\|_{\op}\le P/R_C,\qquad
 h_A\le P R_A,\qquad
 \|\rho_C(U_A)\|_{\op}\le P R_A/R_C .
\end{equation}
Also $\rho_A(U_A)$ is an orthogonal projector. Indeed, each density in \eqref{density} commutes with the permutation action on $C$. For $U_A$ this follows by taking a partial trace of its invariant image projector. By construction the densities vanish on $L_C$. Every nonzero eigenspace is invariant and thus has dimension at least $R_C/P$ by Lemma 3.1. Divide the trace, respectively $1$ or $h_A$, by that lower bound. The dimension estimate follows directly from Section 2. \fin

\lead{Equations imposed on the contractions}
Take any $Y$ of partition rank at most $r$. Write $Y\in\sum_A D_A\otimes\mathcal H_{A^c}$ with $\sum_A\dim D_A\le r$. This is just a choice of column spaces of the cut matrices in its decomposition. If a product of covectors on legs $1,\ldots,k-1$ kills every column of $U_A$ and every vector in $D_A$ on the corresponding sets, it kills both $Y$ and $X-dW$. Writing $E=X-Y$, evaluation at these covectors gives
\begin{equation}\label{killed}
                         d\,W(y)=E(y) .
\end{equation}
Here $Z(y)=(y_1^*\otimes\cdots\otimes y_{k-1}^*\otimes I)Z$ is a vector on the last leg. The identity involves the total error $E$, so no estimate of individual coefficients enters the proof.

\heading{5}{The Gaussian estimates}
Take independent standard circular complex Gaussian columns $x_i\in\mathcal H_i$ for $i<k$. Entries have mean zero and mean square modulus one. We contract by $x_i^*$ throughout. For $Z=W$ or $U_A$, let $Z[i]$ be the result of contracting its ordinary legs before $i$. When $i$ is present, flatten with $i$ as row and all remaining indices as columns. The auxiliary column of $U_A$ is never contracted.

\lead{Operator norms}
At every step $1\le i<k$ for which the leg is present,
\begin{equation}\label{gaussian}
 \E\|W[i]\|_{\op}^2\le P/R_*,\qquad
 \E\|U_A[i]\|_{\op}^2\le P.
\end{equation}
The Gaussian matrix estimate behind \eqref{gaussian} is
\[
 \E\left\|\sum_j g_j M_j\right\|_{\op}^2
 \le C_0\log(2+u+v)
 \max\left\{\left\|\sum_j M_jM_j^*\right\|_{\op},
            \left\|\sum_j M_j^*M_j\right\|_{\op}\right\}
\]
for $u\times v$ matrices and independent standard complex Gaussians. To prove it use the Hermitian dilation with off-diagonal blocks $\sum_j g_jM_j$ and its adjoint. In real standard Gaussian coordinates it has the form $H=\sum_j \xi_j B_j$, with $\sum B_j^2$ having the two variance matrices as diagonal blocks. Gaussian integration by parts gives
\[
 \E\Tr H^{2p}=\sum_j\sum_{l=0}^{2p-2}
 \E\Tr(B_jH^lB_jH^{2p-2-l})
 \le(2p-1)\left\|\sum_j B_j^2\right\|_{\op}\E\Tr H^{2p-2},
\]
where the sum is over all $j$ and $0\le l\le 2p-2$. For the inequality diagonalize $H$ and bound the products of absolute eigenvalues by weighted arithmetic means of their $(2p-2)$nd powers. The case $p=1$ is immediate. Iteration gives $\E\Tr H^{2p}\le(u+v)(2p-1)!!\,\|\sum_jB_j^2\|_{\op}^p$. Use $\E\|H\|_{\op}^2\le(\E\Tr H^{2p})^{1/p}$ and $p=\lceil\log(2+u+v)\rceil$.

Apply this estimate one contracted leg at a time, conditioning on all other Gaussians and bounding each maximum by a sum. The two variance terms put the contracted index on opposite sides of a flattening. After iteration the possible row sets contain $i$ and a subset of the contracted indices. Dimensions have logarithm $O(n+1)$ and there are at most $2^{k-2}$ outcomes. Use \eqref{density}, the inequalities $R_A\le R_C$ for $C\subseteq A$, and the full-row projector bound for $U_A$ to obtain \eqref{gaussian}.

\lead{Small singular values}
The span of a list of vectors can change abruptly under a small perturbation if their Gram matrix is close to singular. We control the number of directions where this can happen. A Frobenius estimate, which bounds the sum of their squared deviations, suffices here.

\lead{A four-party contraction}
If $A=\{1,3\}$, then $U_A[2]$ has entries $\sum_a\bar x_{1,a} (U_A)_{ac,\alpha}$. It is unchanged at step 2 because that leg is absent. At step 3 the row is $c$ and the column is $\alpha$. The array $W[3]$ has already been contracted on both legs 1 and 2. Formula \eqref{wick} compares exactly such arrays.

\heading{6}{A crossing calculation}
Say $B$ ends at $i$ if $\max B=i$, and let $V_B=U_B[i]$ in this case. At step $i$, stack these matrices side by side to form $V$. The empty stack is allowed.

\lead{Lemma 6.1 \enspace The overlap identity}
Let $Z=W$ or $Z=U_A$ with $i\in A$, and denote its ordinary leg set by $J$. For $B$ ending at $i$,
\begin{equation}\label{wick}
 \boxed{\displaystyle
 \E\|V_B^*Z[i]\|^2=\sum_{i\in C\subseteq B\cap J}
                     \Tr\big(\rho_C(U_B)\rho_C(Z)\big).}
\end{equation}
The norm on the left is Frobenius. The set $C$ ranges over subsets of $B\cap J$ containing $i$. In particular no commutation between cut projections is required.

\textbf{Proof.} Expand the squared norm using two copies of each array, one conjugated. A leg before $i$ appearing in only one array pairs within that array. On a shared earlier leg the identity
\[
 \E[x_a\bar x_b x_c\bar x_d]=
            \delta_{ab}\delta_{cd}+\delta_{ad}\delta_{cb}
\]
allows either the two within-array pairings or the two cross-pairings. The matrix multiplication forces the row $i$ to be cross-paired. Later and auxiliary indices pair internally. Calling the set of cross-paired legs $C$, the remaining contraction is
$\sum_{u,v}(\rho_C(U_B))_{uv}(\rho_C(Z))_{vu}$. This is \eqref{wick}. \fin

\lead{The estimates for the stack}
Equation \eqref{wick} implies
\begin{align*}
 \E\|V^*V-I\|^2&\le P r/L^2,\\
 \E\|V^*W[i]\|^2&\le P/L^3,\\
 \E\|V^*U_A[i]\|^2&\le P r/L^2\qquad(i\in A,\ \max A>i).
\end{align*}
For $W$, the term $C=B$ vanishes by orthogonality. A proper $C$ contributes at most $h_B P/R_C$. For $U_A$ and $B\ne A$, a full-set term $C=B\subsetneq A$ or $C=A\subsetneq B$ vanishes by \eqref{trimming}. For a remaining term $C$ is proper in both sets, and \eqref{density} gives
\[
  \Tr\!\big(\rho_C(U_B)\rho_C(U_A)\big)
  \le h_B\|\rho_C(U_A)\|_{\op}
  \le P R_A R_B/R_C\le P r/L^2 .
\]

For the diagonal block $B=A$, the full-set term is $\Tr(\rho_B(U_B)^2)=h_B$. Since $\E V_B^*V_B=I$ by isotropy, subtracting the identity from the Gram matrix cancels this term exactly. Off-diagonal blocks use the preceding argument. Summing over the bounded number of cuts proves the three estimates.

The scale separation in \eqref{scales} applies only after the full-set terms have disappeared. This is the reason for trimming in \eqref{trimming}.

\lead{A check on complex conjugation}
For $B=\{1,3\}$ at $i=3$, \eqref{wick} with $Z=W$ has terms for $\{3\}$ and $\{1,3\}$. The second is zero. The program \texttt{wick\_checks.py} expands 32 instances of \eqref{wick} over a finite product distribution matching the Gaussian moments used in the calculation. It also tests two crossing generator spaces after adaptive contraction.

\heading{7}{Adaptive elimination}
At step $i<k$ evaluate every $U_B$ and a basis of every $D_B$ ending at $i$ on the previously chosen covectors $y_j^*$. Let $\Delta_i$ be the orthogonal projector onto the span of these resulting vectors on leg $i$, and put
\[
                         y_i=(I-\Delta_i)x_i .
\]
The projector is determined by $x_1,\ldots,x_{i-1}$. It is measurable, for instance by the matrix pseudoinverse formula. Every required generator vanishes at the end. Thus \eqref{killed} holds for every realization. Write $Z'[i]$ for partial contraction by the $y_j^*$ in place of the $x_j^*$.

\lead{Inductive bounds}
With probability $1-O_k((n+1)^{-8})$, at all stages,
\begin{equation}\label{adapted}
 \|W'[i]-W[i]\|^2\le P/L^3,\qquad
 \|U_A'[i]-U_A[i]\|^2\le P r\quad(\max A\ge i).
\end{equation}
As before, $P$ may change and $P r$ means a polynomial times $r$. Apply Markov's inequality with factor $(n+1)^8$ to \eqref{gaussian} and to the three expectations in Section 6. We will also impose the conditional Markov events below. There are $O_k(1)$ events, so a union bound suffices. We apply each conditional estimate before intersecting events, since some earlier bounds involve later Gaussian variables.

Initially the differences vanish. Let $V'$ be the perturbed stack at step $i$. We have
\[
             \|V^*V-I\|^2\le P r/L^2,\qquad \|V'-V\|^2\le P r .
\]
At most $P r$ singular values of $V'$ are below $1/2$, counting column kernels. Indeed remove the right singular directions of $V$ with singular values below $3/4$, and of $V'-V$ with singular values above $1/4$. The numbers of discarded directions are bounded by $(1-9/16)^{-2}\|V^*V-I\|^2$ and $16\|V^\prime-V\|^2$. On the orthogonal complement of these discarded directions $V'$ is bounded below by $1/2$.

The projector onto the left singular directions of $V'$ at or above $1/2$ is at most $4V'V'^*$. The rest of $\Delta_i$ has rank at most $P r$, including the arbitrary generators. For $Z=W$, or $Z=U_A$ with $i\in A$ and $\max A>i$, it follows that
\begin{equation}\label{discarded}
 \|\Delta_i Z[i]\|^2\le
 8\|V^*Z[i]\|^2+
       (8\|V'-V\|^2+P r)\|Z[i]\|_{\op}^2 .
\end{equation}
To see \eqref{discarded}, bound the good part by $4\|(V')^* Z[i]\|^2$ and expand $(V')^*=V^*+(V'-V)^*$. Bound the remaining part by its rank times the squared operator norm. By \eqref{gaussian} and Section 6 this is at most $P/L^3$ for $W$, since $r/R_*=L^{-4}$, and at most $P r$ for the remaining arrays.

\lead{Passing to the next leg}
Condition on the past. The next difference is $x_i^*((I-\Delta_i)Z'[i]-Z[i])$ up to rearrangement. Its conditional mean squared norm is
\[
 \|(I-\Delta_i)(Z'[i]-Z[i])\|^2+\|\Delta_i Z[i]\|^2
\]
by orthogonality and isotropy. The event that the squared norm exceeds $(n+1)^8$ times this conditional mean has unconditional probability at most $(n+1)^{-8}$. Intersecting these events of success with the earlier bounds proves \eqref{adapted} by induction. An absent leg changes nothing.

\clearpage\renewcommand{\runningtopic}{Asymptotic partition rank}
\heading{8}{The comparison and the limit}
Choose $a$ in $L=(n+1)^a$ large enough that the first squared error in \eqref{adapted} is at most $(n+1)^{-6}$. This is legitimate because the exponents hidden in $P$ come from the fixed-format bounds, a fixed Markov factor and at most $k-1$ rounds of \eqref{discarded}. None depends on $a$.

The final vector $W[k]$ has mean squared norm one and fourth moment at most $2^{k-1}$. This follows by conditioning at each contraction, using $\E\|g^*B\|^4=(\Tr BB^*)^2+\Tr((BB^*)^2)$. Cauchy--Schwarz bounds the mean square lost on the exceptional event of \eqref{adapted} by $O_k(n^{-4})$. The triangle inequality in $L^2$ on the good event therefore gives
\[
                 (\E\|W'[k]\|^2)^{1/2}\ge 1-O_k(n^{-3}).
\]
For any fixed error $E$, successive conditioning gives $\E\|E(y)\|^2\le\|E\|^2$, since the next orthogonal projector depends only on the past. From \eqref{killed},
\[
 \|E\|\ge (1-1/n)d,\qquad d\ge d_n(X,\log r+a4^{k-1}\log(n+1)).
\]
The second inequality holds because every staggered threshold is at most $\log r+a4^{k-1}\log(n+1)$. If $d=0$ the lower bound is automatic. Take the infimum over $Y$ and enlarge $C$ for the upper estimate. This proves Theorem 2. \fin

\lead{Proof of Theorem 1}
For $X=T\pow n$ membership just above the threshold in \eqref{bn} gives
$\PR(X)\le (n+1)^C e^{n b_n(T)}$. Conversely, apply \eqref{comparison} with $r=\PR(X)$ and $e_r(X)=0$. It gives $n b_n(T)\le\log r+C\log(n+1)$. Enlarging $C$ handles bounded $n$.

The crucial property comes from the definition by words. Concavity of entropy gives, after regrouping,
\begin{equation}\label{inclusion}
                 \cK_n(s)\otimes\cK_m(t)\ \subseteq\ \cK_{n+m}(s+t).
\end{equation}
Indeed, if the block frequencies are $p,q$, then
\[
 (n+m)\Ent\!\left(\frac{np+mq}{n+m}\right)\ge n\Ent(p)+m\Ent(q).
\]
A word below the combined threshold must therefore have a block below its own threshold. The same one-copy matrix acts on both blocks. Any product of two annihilating forms therefore vanishes on that word with arbitrary complementary coordinates. In particular the product of two witnesses pairing nontrivially with the powers is again a witness. Thus $(n+m)b_{n+m}\ge nb_n+mb_m$. Since $b_n$ is bounded above, Fekete's lemma gives the limit in Theorem~1. We have also proved
\begin{equation}\label{distance}
                       d_{n+m}(s+t)\ge d_n(s)d_m(t).
\end{equation}

\textbf{Descent.} Over any characteristic-zero field, \eqref{low} is defined by the same rational coefficient vectors. Membership is preserved and reflected by extension. The upper decomposition uses linear algebra over the base field. For any decomposition, its coefficients and the entries of $T$ generate a finitely generated extension of $\Q$. Embed that field into $\C$. The membership tests are unchanged, so the complex lower estimate applies to the given decomposition. Taking the minimum proves the bound over $K$.

\heading{9}{Consequences for exact rank}
\lead{Products}
The same finite comparison applies to $T\pow n\boxtimes S\pow n$ with the group $\mathfrak S_n\times\mathfrak S_n$ permuting the two sets of positions independently. On every cut use the low projector onto pairs of shapes satisfying
\[
                  n\Ent(\lambda/n)+n\Ent(\mu/n)<s.
\]
To check this extension, the number of pairs and their multiplicities are polynomial, the dimensions of the irreducibles multiply, and the nested projectors commute by the same group-algebra argument. Hence \eqref{trimming}--\eqref{density} hold. The Gaussian estimates use only those bounds and logarithmic dimensions $O(n)$, so \eqref{comparison} follows unchanged. This is a separate test on the product, with its own permutation group.

Take $s=n(b_n(T)+b_n(S))$. Each low pair has at least one factor low at its individual threshold. Thus the tensor product of individual high witnesses pairs nontrivially with the product and annihilates the low sum. By \eqref{comparison}, the log-rank of the product power is at least $s-O(\log(n+1))$. Passing to the limit and using descent proves supermultiplicativity.

\lead{Geometric rank, border rank and algebraic loci}
Border partition rank is the least $r$ for which the tensor lies in the Zariski closure, over an algebraic closure, of the locus $\PR\le r$. The geometric rank $\GR$ is the codimension over an algebraic closure of the locus of tuples of covectors on the first $k-1$ legs whose contraction is zero. Chen and Ye \paperref{CY}, Theorem 4.11, give $\GR\le\PR\le 6(2^{k-1}-1)^2\GR$ over perfect infinite fields. Every field of characteristic zero meets these hypotheses. Thus the same exponential rate holds for $\GR$. For border partition rank one can argue directly. At fixed $n,r$, the vanishing of $\Pi_n(\log r+C\log(n+1))X$ is a linear condition on invariant $X$, but nearby approximants need not be invariant. That is precisely why \eqref{comparison} is stated for arbitrary approximants. The complex rank-at-most-$r$ locus is constructible by polynomial parametrization, so its Euclidean and Zariski closures agree. Apply \eqref{comparison} at distance zero. The algebraic closure version over other characteristic-zero fields follows by extension of algebraically closed fields, since these closures are defined by elimination over $\Q$.

For any fixed $c\ge1$, the condition $\widetilde{\PR}(T)\le c$ is equivalent to
\[
              T\pow n\in\cL_n(s)\quad\text{for all }n\ge1,\quad s>n\log c.
\]
Each is a collection of homogeneous polynomial equations over $\Q$. Their intersection is closed, and a finite set suffices by Noetherianity. For $0\le c<1$ the sublevel set consists of zero alone, and for $c<0$ it is empty.

\lead{Partition rank one and large slice rank}
Two independent maximally entangled pairs on $12$ and $34$, each of size $q$, have partition rank one across $12|34$. Their single-party entropies are all $\log q$, and their powers have slice rank $q^n$. Indeed the four one-leg densities are uniform on dimension $q^n$. A cover of cost $r$ captures squared mass at most $r/q^n$ by the union bound on commuting leg projections. A test limited to singletons therefore misses the exact obstruction even on this four-party example.

\clearpage\renewcommand{\runningtopic}{Approximation exponents}
\heading{10}{The success probability below threshold}
There is a simpler one-shot consequence of adaptive contraction that does not require any symmetry. For any complex tensor $T$ of order $k$, let $K_{r,A}(T)$ be the sum of the $r$ largest eigenvalues of $\rho_A(T)$, padded by zeros. For a matrix $M$ write $K_r(M)$ for the sum of its first $r$ squared singular values. Put
\[
 F_r(T)=\sup_{\|Y\|=1,\ \PR(Y)\le r}|\langle T,Y\rangle|^2
       =\|T\|^2-e_r(T)^2 .
\]
The equality follows by optimizing one scalar. Let $D$ be the product of the actual leg dimensions in this section.

\panel{\textbf{Theorem 3 \enspace A one-shot comparison.} For every $r\ge1$,
\begin{equation}\label{one-shot}
 \max_A K_{r,A}(T)\le F_r(T)\le
     C_k\log^{\,k-2}(2+D)\sum_{A\in\mc}K_{r,A}(T).
\end{equation}
In addition, $F_r(T)^2\le r\sum_A\Tr(\rho_A(T)^2)$.}

\textbf{Proof.} Singular value truncation across a single cut gives the lower bound. For a unit competitor $Y$ use only its arbitrary generators $D_B$ in Section 7. Let $r_i$ be their total number ending at $i$. Conditional on the retained $y$'s, the discarded parts $x_i-y_i$ are independent centered Gaussians on the discarded spaces. Indeed one can generate the retained sequence first, then generate independent discarded parts with the resulting projectors. The joint law is the original one by successive conditioning, because the projectors depend only on past retained values. Consequently $\E[Y(x)\mid y]=Y(y)=0$ by multilinearity. Isotropy and Cauchy--Schwarz give
\begin{align*}
 |\langle T,Y\rangle|^2
 &=|\E\langle T(x)-T(y),Y(x)\rangle|^2\\
 &\le \E\|T(x)-T(y)\|^2
 \le\sum_{i<k}\E\|\Delta_i T[i]\|^2
 \le\sum_{i<k}\E K_{r_i}(T[i]).
\end{align*}
Here $K_0=0$. To see the middle bound, put $a_i=\E\|T'[i]-T[i]\|^2$, with the prime denoting evaluation on the retained vectors. The conditional orthogonality identity of Section~7 gives $a_{i+1}\le a_i+\E\|\Delta_i T[i]\|^2$. Sum from $a_1=0$ to $a_k$.

For the purity bound, apply Cauchy--Schwarz using $K_{r_i}(M)^2\le r_i\Tr((MM^*)^2)$ and $\sum r_i\le r$. The same pairings as in \eqref{wick}, now with the two arrays equal to $T$ and with all later legs as column indices, give
\[
                 \E\Tr((T[i]T[i]^*)^2)
                     =\sum_{A:\max A=i}\Tr(\rho_A(T)^2).
\]
Each cut occurs exactly once. Thus
\[
 \sum_{i<k}\E K_{r_i}(T[i])
 \le \left(\sum_{i<k} r_i\right)^{1/2}
      \left(\sum_{A\in\mc}\Tr(\rho_A(T)^2)\right)^{1/2}.
\]
This proves the second assertion. In particular $\PR(T)\ge\|T\|^4/\sum_A\Tr(\rho_A(T)^2)$ for $T\ne0$.

\heading{11}{From one cut to every cut}
It remains to control the last sum of expected $K_{r_i}$ in Section 10. Let $M=\sum_jg_jM_j$ be a circular Gaussian series of rectangular matrices and let $L=\sum_j M_jM_j^*$, $R=\sum_j M_j^*M_j$. Write $\ell_r(L)$ for the sum of the top $r$ eigenvalues of $L$.

Take the leading $r$-dimensional spectral projections $P_L,P_R$, or the entire spaces if smaller. Split
\[
 M=P_L M+(I-P_L)MP_R+(I-P_L)M(I-P_R).
\]
The first two terms have expected squared Frobenius norms at most $\ell_r(L)$ and $\ell_r(R)$. The last has both variance operators bounded in norm by $\max(\ell_r(L),\ell_r(R))/r$ by compression. Use Section 5 and $K_r(B)\le r\|B\|_{\op}^2$. The square root of $K_r$ is a norm, as is seen by taking the supremum of the Frobenius norms after rank-$r$ row projection. We obtain
\[
 \E K_r(M)\le C_1\log(2+u+v)\big(\ell_r(L)+\ell_r(R)\big).
\]
Iterating on $T[i]$ opens the two possible sides for each of the $i-1$ contracted legs. The resulting terms are $K_{r_i,A}(T)$ for $\max A=i$. There are at most $k-2$ iterations. This proves \eqref{one-shot}. \fin

\lead{Exact exponential decay}
For a unit tensor $\psi$ put $\Psi_n=\psi\pow n$. Let $p_A$ list the positive eigenvalues of $\rho_A(\psi)$, $S_A=\Ent(p_A)$ and $h=\min_A S_A$. For any $R\ge0$ and integers $r_n\ge1$ with $\log r_n=nR+o(n)$,
\begin{equation}\label{exponent}
 \lim_n-\frac1n\log F_{r_n}(\Psi_n)=
 \min_{A\in\mc}\ \min_{q}
 \left\{D_{\mathrm{KL}}(q\Vert p_A)+[\Ent(q)-R]_+\right\}.
\end{equation}
The inner minimum is over laws on the positive support. In an individual cut, a word of type $q$ has probability $e^{-n(\Ent(q)+D_{\rm KL}(q\Vert p_A))}$. The optimal choice of $r_n$ words can take at most the smaller of the type size and $r_n$ from each type. Taking that number from the best single type gives a matching bound to polynomial factors. Approximation of laws by types proves the formula since \eqref{one-shot} loses only polynomial factors on powers.

Here $[x]_+=\max(x,0)$ and $D_{\rm KL}(q\Vert p)=\sum_j q_j\log(q_j/p_j)$. For $R<h$ the right side is positive. For $R>h$ the best single cut has an approximation with exponentially small error, by retaining all empirical types of entropy at most a number strictly between $h$ and $R$. Thus the fixed-error log-rate equals $h$. This remains true for errors $\delta_n\in(0,1)$ with $-\log\delta_n=o(n)$ and $-\log(1-\delta_n^2)=o(n)$.

\lead{A consequence for flat states}
If all cut marginals are proportional to projections of ranks $D_A$, then $h=\min_A\log D_A$. The one-shot purity bound and the cheapest flattening give, for every $n$,
\[
      \frac{1}{\sum_A D_A^{-n}}\le \PR(\Psi_n)\le (\min_A D_A)^n.
\]
Thus the exact limiting root is the minimum cut rank. The lower bound loses only a factor bounded by the number of cuts. For the alternating tensor of order $k$, the normalized $j$-leg marginal is the uniform state on the exterior power of dimension $\binom{k}{j}$. This follows by grouping permutation terms according to the set of letters on those legs. Its exact limiting root over characteristic zero is therefore $k$, whereas $\PR(\det_4)=3$ for one copy \paperref{LM}, Corollary~3.6.

\heading{12}{The full precision law}
For a unit tensor define $p_n(\delta)$ to be the least partition rank of a tensor within distance $\delta$ of $\Psi_n$. Here the distance is at most $\delta$. The infima in $e_r$ will only be used with strict slack. For $a>0$ put
\begin{equation}\label{precision}
 \mathcal R(a)=\sup\{s/m:\ m\ge1,\ s\ge0,\ d_m(s)>e^{-ma}\}.
\end{equation}
Here $d_m(s)$ uses $\Psi_m$. This is a regularized formula in finite linear algebra. It needs no optimization over partitions of the tensor into summands.

\panel{\textbf{Theorem 4 \enspace Exponential precision.} For $0<\delta_n<1$ with $-n^{-1}\log\delta_n\to a\in(0,\infty)$,
\[
                    \lim_n n^{-1}\log p_n(\delta_n)=\mathcal R(a).
\]
For superexponentially small positive errors the same assertion holds with $\mathcal R(\infty)=\sup_m b_m(\psi)$. The function $\mathcal R$ is nondecreasing and concave on $(0,\infty)$, with limits $h$ and $\log\widetilde{\PR}(\psi)$ at its endpoints.}

\textbf{Lower bound.} Set $r_n=p_n(\delta_n)$. Fix a witness $(m,s)$ in \eqref{precision}. For $n=lm+j$, $0\le j<m$, \eqref{distance} and $d_j(0)=1$ give $d_n(ls)\ge d_m(s)^l$, with the empty block interpreted as one. If $\liminf_n n^{-1}\log r_n<s/m$, pass to a subsequence with a fixed gap below $s/m$. Eventually $\log r_n+C\log(n+1)\le ls$ on this subsequence. The lower half of \eqref{comparison} contradicts the requested precision. This works also when $a=\infty$ for any witness of positive norm.

\textbf{Upper bound.} Take $\mathcal R(a)<u<v$. Choose a rational fraction $\gamma<1$ with $\gamma v>u$ and choose $\eta>0$ so that $\gamma(a+\eta)<a$. If $d_n(nv)>e^{-n(a+\eta)}$ for any $n$, concatenate copies of this witness with threshold-zero copies of the same length in proportions $\gamma,1-\gamma$. Equation \eqref{distance} yields a witness at rate $\gamma v>\mathcal R(a)$, impossible. Thus projection gives an approximant of rank $\le\operatorname{poly}(n)e^{nv}$ within the desired error eventually. For $a=\infty$ use the exact decomposition.

\textbf{Shape of the curve.} Concatenating two strict witnesses in any rational proportions of total lengths, and approaching a desired proportion within the strict cost slack, gives concavity. Monotonicity follows from \eqref{precision}. Every positive witness eventually qualifies as $a$ increases. At the left endpoint, \eqref{exponent} gives the lower bound $h$, and any rate above $h$ gives exponentially small error as just shown. \fin

For three legs this includes slice approximation, for which Yan and Gan \paperref{YG}, Theorem~1.2, give a one-copy formula. Formula \eqref{precision} treats unrestricted crossing cuts.

\lead{From a single block to all large powers}
For a fixed block, a single nonzero high projection is a lower certificate on the exact limiting root. For positive error exponents the same vector must also retain enough norm. Equation \eqref{distance} is why a strict certificate at one block length controls \emph{every} sufficiently large power. It avoids assuming any finite-power product inequality for partition rank itself.

\clearpage\renewcommand{\runningtopic}{The critical window}
\heading{13}{A gap for the sum of low projections}
To analyze the critical window we need an estimate on the \emph{angles} between the spaces in \eqref{trimming}. Here use arbitrary thresholds $s_A$ with $R_A=e^{s_A}$ satisfying
\begin{equation}\label{spacing}
          R_A/R_C\le(n+1)^{-b}\quad(\varnothing\ne C\subsetneq A)
\end{equation}
for sufficiently large fixed $b$. Write $J_A$ for the projector onto the untrimmed $L_A$ and $P_A$ for that onto $U_A$, with identity on the remaining legs. Let $\Pi$ be the projection onto the common high space. Put $S=\sum_A P_A$.

\lead{Lemma 13.1 \enspace A lower bound on the nonzero spectrum}
Put $m=|\mc|$. For every fixed $u>0$, choosing $b$ sufficiently large gives $0\le\epsilon_n\le(n+1)^{-u}$ such that, for all sufficiently large $n$,
\begin{equation}\label{angle}
 S^2\ge(1-(m-1)\epsilon_n) S,\qquad
 I-\Pi\le\frac{1}{1-(m-1)\epsilon_n}\sum_A J_A .
\end{equation}
For disjoint sets the projections commute. For strictly nested ones the trimmed projections are orthogonal. Suppose $A=C\cup D$, $B=C\cup E$ with nonempty disjoint $C,D,E$. Fixing a basis index $c$ of $\mathcal H_C$ in the isometries $U_A,U_B$ gives matrices $A_c:\C^{h_A}\to\mathcal H_D$ and $B_c:\C^{h_B}\to\mathcal H_E$. The overlap of the extended isometries gives
\begin{align*}
 \|P_AP_B\|_{\op}
 &=\left\|\sum_c A_c^*\otimes B_c\right\|_{\op}\\
 &\le \left\|\sum_c A_cA_c^*\right\|_{\op}^{1/2}
       \left\|\sum_c B_cB_c^*\right\|_{\op}^{1/2}
 \le P\sqrt{R_A R_B/(R_D R_E)}\le\epsilon_n .
\end{align*}
If either trimmed space is zero the bound is immediate. Otherwise the first inequality factors the sum through the block column with entries $A_c^*\otimes I$ followed by the row with entries $I\otimes B_c$. The two densities in the last estimate are on $D,E$, both proper subcuts. Lemma 4.1 applies without the special scales of Section 4. Now expand $\|Sv\|^2$. Disjoint pairs contribute nonnegatively, nested pairs give zero and the other cross terms are bounded by $2\epsilon_n\|P_Av\|\|P_Bv\|$. This proves the first inequality. The range of $S$ is the entire low sum, so the second follows by spectral calculus and $P_A\le J_A$. \fin

\lead{One nearby vector for all cuts}
For $\Psi_n$, thresholds $s_A=n(h-\eta)+O(\log n)$ satisfying \eqref{spacing} give $\|\Pi\Psi_n-\Psi_n\|=e^{-\Omega(n)}$ for each fixed $\eta>0$. Indeed the individual low probabilities decay exponentially by spectrum estimation \paperref{KW}, and \eqref{angle} bounds the whole loss. The normalized projected vector has every cut density bounded in operator norm by $P e^{-n(h-\eta)}$ by \eqref{density}. The same spectrum estimate controls a high threshold on a minimizing cut.

For completeness, write $\rho_A=\rho_A(\psi)$ and let $p$ be its decreasing spectrum. In the shape-$\lambda$ sector a word with counts $\nu$ has probability $\prod_jp_j^{\nu_j}\le\prod_jp_j^{\lambda_j}$ by dominance, first for positive $p$ and then by continuity. Lemma~3.1 therefore gives
\[
 \Tr(P_\lambda\rho_A^{\otimes n})\le P\exp\!\big(-nD_{\mathrm{KL}}(\lambda/n\Vert p)\big).
\]
A fixed entropy gap separates $\lambda/n$ from $p$. Relative entropy has a positive infimum there, and the number of shapes is polynomial.

\heading{14}{The critical window}
Call the cuts attaining $h$ active. Write $\rho_A=\rho_A(\psi)$, let $K_A=-\log\rho_A$ on its support and zero on the kernel, and extend it by the identity on the other tensor factors. Put $X_A=K_A-S_A I$, $\omega(B)=\langle\psi,B\psi\rangle$, and $\mathcal M=\{A\in\mc:S_A=h\}$.

\panel{\textbf{Theorem 5 \enspace Gaussian fluctuations across the minimizing cuts.} Let $(G_A)_{A\in\mathcal M}$ be a centered real Gaussian with covariance $\Sigma_{AB}=\omega(X_AX_B)$, allowing singular covariance. Put $Z=\min_{A\in\mathcal M}G_A$. At each $z$ where no active coordinate has an atom at $z$, for $s_n=nh+\sqrt n\,z+o(\sqrt n)$,
\begin{equation}\label{critical}
        d_n(s_n)^2\longrightarrow\Prob\{Z\ge z\},\qquad
        e_{\lfloor e^{s_n}\rfloor}(\Psi_n)^2\longrightarrow\Prob\{Z\ge z\}.
\end{equation}
We allow rank zero in the second expression, with error one. For every $0<\delta<1$,
\[
 \log p_n(\delta)=nh+\sqrt n\,q_\delta+o(\sqrt n),
 \qquad q_\delta=\inf\{z:\Prob(Z\le z)\ge1-\delta^2\}.
\]}

The result concerns optimal approximation by a sum over arbitrary cuts. Nilsson \paperref{N} studies a different task, simultaneous bounds on tree ranks, using ordered fluctuations. Two points are needed here. The minimum cuts can cross. Moreover, even perfect control of a product of projectors need not control projection onto their intersection. We handle the first issue by equality in strong subadditivity and the second by \eqref{angle}.

\lead{Why the covariance is real}
For nested $A,B$, the expectation of $[K_A,K_B]$ is zero by taking the trace in the larger marginal, which commutes with its own logarithm. Disjoint sets commute directly. For crossing $A,B\in\mathcal M$, strong subadditivity \paperref{Wa}, Theorem~5.36, gives
\[
                   2h=S_A+S_B\ge S_{A\cap B}+S_{A\cup B}\ge2h .
\]
Both new sets are nonempty and avoid the last leg. Along $\psi(t)=e^{itK_B}\psi$, differentiate the nonnegative entropy gap at its minimum. The derivative of $S_D$ is $i\omega([K_D,K_B])$. All terms except the one for $A$ vanish by nesting. Hence $\omega(X_AX_B)$ is real. Positivity of the covariance follows by taking the expectation of a square.

The derivative also holds at singular marginals. On the positive eigenvalue cluster use the trace derivative of $-x\log x$. The mass transferred to the original kernel is $O(t^2)$ by projection of the pure vector. The sum of the new small eigenvalues is bounded by this mass by the minimum principle, so their total entropy is $O(t^2|\log |t||)$. The trace derivative has no contribution from that cluster. This justifies the differentiation without a full-rank assumption.

\lead{The fluctuation scale}
On each cut the fluctuation of the measured shape entropy agrees, to first order, with the fluctuation of the sum of $n$ information operators. To use this on several cuts, Section 15 makes that approximation stable under the small rotations created by the other tests. Section 16 then obtains a classical joint law although the tests themselves need not commute.

\heading{15}{Replacing a shape by an observable}
Let $P^A_\lambda$ be the shape projectors of Section 3 on $A$, extended by identity. Consider the two centered observables
\[
 Y_{A,n}=\sqrt n\left(\sum_\lambda \Ent(\lambda/n)P^A_\lambda-S_A I\right),
 \qquad D_{A,n}=n^{-1/2}\sum_{j=1}^n X_A^{(j)} ,
\]
where the superscript indicates one position. For fixed $A$ they commute. We first compare them on product vectors that are slightly perturbed. This extra uniformity permits products involving different cuts.

\lead{Lemma 15.1 \enspace Stability under small rotations}
For fixed real $u$ and unit vectors $\psi_n$ with $\|\psi_n-\psi\|=O(n^{-1/2})$,
\begin{equation}\label{observable}
           \|(e^{iuY_{A,n}}-e^{iuD_{A,n}})\psi_n\pow n\|\longrightarrow0.
\end{equation}
\textbf{Proof.} Put $m=\dim V_A$, $\sigma=(1-1/n)\rho_A+I/(nm)$ for $n\ge2$, and on $\mathcal H_A$ set
\[
              B=-\log(\sigma^{\otimes n})-
                          n\sum_\lambda\Ent(\lambda/n)P^A_\lambda.
\]
The two terms commute and $B\ge0$. In an eigenbasis of $\sigma$ a word of frequencies $\mu$ can contribute to shape $\lambda$ only if $\mu$ is majorized by $\lambda/n$. Its cross-entropy relative to the spectrum of $\sigma$ is at least $\Ent(\mu)\ge\Ent(\lambda/n)$. By Lemma 3.1,
\[
             \Tr(\sigma^{\otimes n} e^B)
              =\sum_\lambda e^{-n\Ent(\lambda/n)}\rank P^A_\lambda\le P .
\]
The ranks here are on $\mathcal H_A$ alone. The event $B>\eta\sqrt n$ thus has probability at most $P e^{-\eta\sqrt n}$ in $\sigma^{\otimes n}$ for each fixed $\eta>0$.

Write $\psi_n=a_n\psi+b_n\phi_n$, with $\phi_n$ a unit vector orthogonal to $\psi$ and $|b_n|=O(n^{-1/2})$. Identical vectors up to phase require only the first term. The sum of product terms with more than $J$ copies of $\phi_n$ has squared norm $O(1)/(J+1)$ by orthogonality and the binomial mean. Each of the $O_J(n^J)$ remaining unit product vectors has $A$-density bounded in positive order by
\[
                         (1-1/n)^{-n}(nm)^J \sigma^{\otimes n}.
\]
For fixed $J$ the event projection has exponentially small norm in $\sqrt n$ on each term. The triangle inequality absorbs the polynomial number of terms. Letting $J$ increase gives convergence in probability on the perturbed product.

On the support of $\rho_A$, replacing $-\log\sigma$ by $K_A$ costs $O(1/n)$ per position. On its kernel it costs $\log(nm)$, but the expected number of kernel occurrences is $O(1)$ by the squared distance to $\psi$. Thus the difference of the two commuting observables tends to zero in probability. Boundedness of the exponential differences proves \eqref{observable}. \fin

\heading{16}{Ordered tests and the actual intersection}
For any fixed list $A_1,\ldots,A_l$ with repetitions allowed, telescope from the right in an ordered product of $e^{iu_jY_{A_j,n}}$. Any suffix of the corresponding $D$-exponentials sends $\Psi_n$ to a product of the form in \eqref{observable}. Taking the expectation, replacing all factors costs $o(1)$. A one-copy Taylor expansion gives
\begin{align*}
 \omega\left(\prod_j e^{iu_j X_{A_j}/\sqrt n}\right)^n
 \longrightarrow
 \exp\left(-\tfrac12\sum_j u_j^2\omega(X_{A_j}^2)
             -\sum_{j<l'}u_ju_{l'}\omega(X_{A_j}X_{A_{l'}})\right).
\end{align*}
On active indices this is the characteristic function of the classical Gaussian in Section 14. For arbitrary indices the limit remains continuous. Fourier inversion and dominated convergence give the corresponding mixed products of exponentials and smooth compactly supported functions.

\lead{Sharp high-entropy tests}
Take thresholds $s_{A,n}=nh+\sqrt n\,z+o(\sqrt n)$ on every cut. For the raw high projectors $\hi_A=I-J_A$, the threshold in $Y_{A,n}$ tends to $z$ on active cuts and to $-\infty$ on inactive cuts. For any fixed ordered product of such tests its expectation tends to the probability that the corresponding active Gaussian coordinates are all at least $z$.

Here are details of the indicator passage. Replace factors from the right. Once the suffix $F_n$ consists of smooth active contractions and identities, consider the spectral measure of the next $Y_{A,n}$ in $F_n\Psi_n$. Its characteristic function converges by the mixed-product calculation, including the adjoint suffix. The limit is continuous at zero, so these finite positive measures converge weakly and are tight by the continuity theorem, also when their mass tends to zero. Inactive factors can therefore be replaced by identity. For an active factor the limit measure is the marginal of the Gaussian weighted by $|F(G)|^2$. It has no atom at $z$. The squared error of replacing the indicator by a smooth compactly supported contraction $g$ thus tends to
\[
              \E\left[|\ind_{\{G_A\ge z\}}-g(G_A)|^2 |F(G)|^2\right],
\]
which can be made arbitrarily small. All remaining left factors are contractions. The same approximations hold in the classical expression, proving the assertion.

\lead{Passing to the intersection}
First separate the thresholds by $O(\log(n+1))$ so that \eqref{spacing} holds. Put $x=\prod_A\hi_A\Psi_n$ in any fixed order. The preceding argument gives $\|x\|^2\to\Prob(Z\ge z)$ and $\|J_Bx\|^2\to0$ for every $B$ by repeated tests. By \eqref{angle}, $\|x-\Pi x\|\to0$. Since $\Pi x=\Pi\Psi_n$, this proves the first limit in \eqref{critical} for these thresholds. For example, choose $s_{A,n}=s_n+b(k-|A|)\log(n+1)$ for the upper offsets and $s_{A,n}=s_n-b|A|\log(n+1)$ for the lower offsets. Monotonicity squeezes the desired norm. Equation \eqref{comparison} proves the second limit when the rank grows. If $h=0$, a cut has rank one and the claims follow directly.

\clearpage\renewcommand{\runningtopic}{Simultaneous smoothing}
\heading{17}{Simultaneous quantum smoothing}
To finish Theorem 5, note that $Z$ has no atoms except possibly zero. Its support is the closure of the image of a linear subspace under the continuous minimum map, hence an interval. Every relatively open nonempty interval inside the support has positive mass. Therefore continuity points below and above the stated quantile give strict tests on opposite sides of $\delta^2$. Choose such points $z_-<q_\delta<z_+$ arbitrarily close to $q_\delta$. By \eqref{critical}, ranks $\lfloor e^{nh+\sqrt n\,z_-}\rfloor$ eventually have error strictly above $\delta$, and those at $z_+$ have infimum strictly below $\delta$. This brackets the least attainable rank even at an atom or for a constant law. \fin

Let $\rho$ be a mixed state of $k-1$ finite systems. Choose any purification $\psi$ on those systems and a final reference, and use $h,Z$ of Section 14. Here $h$ is the minimum of the entropies of \emph{all nonempty subsystems of the original state}, including the entire original state. All required expectations are intrinsic to $\rho$.
Define
\[
 M_n(s)=\sup_{\sigma}\ \mathrm F(\rho^{\otimes n},\sigma),\qquad
 \mathrm F(\rho,\sigma)=\|\sqrt\rho\sqrt\sigma\|_1^2 ,
\]
where $\sigma$ is normalized, $\|\sigma_A\|_{\op}\le e^{-s}$ for every nonempty $A\subseteq[k-1]$, and the supremum of the empty set here is zero. The subscript $1$ denotes trace norm.

\panel{\textbf{Theorem 6 \enspace Simultaneous smoothing at a common threshold.} If $s_n=nh+\sqrt n\,z+o(\sqrt n)$ and $\Prob(G_A=z)=0$ for every active cut $A$, then
\[
                          M_n(s_n)\longrightarrow\Prob(Z\ge z).
\]
Below $h$ by a fixed positive rate, fidelity tends to one exponentially fast. Above it by a fixed positive rate, fidelity tends to zero exponentially fast.}

\textbf{Proof.} For the lower bound raise the common threshold by $b\log(n+1)$ for a sufficiently large constant $b$. If the limiting probability is positive, normalize the projection of $\Psi_n$ onto that joint high space. Its densities are bounded by $P e^{-s_n}(n+1)^{-b}$ by the invariance argument in \eqref{density}. The reduced state is feasible, with fidelity at least the squared projection norm by purification. If the limit is zero the lower bound is automatic.

For each admissible state, Uhlmann's theorem \paperref{Wa}, Theorem~3.22, gives a purification $\phi$ attaining its fidelity overlap with $\Psi_n$, enlarging the reference if necessary. The cut projectors ignore that reference. Lower the thresholds by $b_A\log(n+1)$ with all $b_A$ large and increasing in $|A|$ so that \eqref{spacing} holds. Then $\|J_A\phi\|^2\le\dim L_A(s_{A,n})e^{-s_n}=o(1)$. By \eqref{angle}, $\|(I-\Pi)\phi\|=o(1)$ uniformly. Hence $|\langle\phi,\Psi_n\rangle|\le\|\Pi\Psi_n\|+o(1)$. Section 16 gives the limit. For $s_n\ge n(h+\eta)$ use just a minimizing cut at threshold $n(h+\eta/2)$. Its high-sector probability for the input is exponentially small by \paperref{KW}, and its low-sector probability for the competitor is exponentially small by the dimension bound. Cauchy--Schwarz bounds the overlap by the sum of their square roots. For $s_n\le n(h-\eta)$ apply Section 13 with half the slack. \fin

Drescher and Fawzi \paperref{DF} study simultaneous smoothing of marginal spectra. Collins \paperref{Co} disproves the general assertion with each marginal at its own entropy rate. Here every marginal has the same floor, set by the minimum entropy. Equality in strong subadditivity at crossing minimum cuts is what makes this critical window classical.

\clearpage\renewcommand{\runningtopic}{The four-cycle}
\heading{18}{Crossing minimum cuts on a four-cycle}
Arrange four parties on a cycle. Put an identical pure entangled pair with nonuniform positive Schmidt probabilities on each edge, and group the two endpoint systems at each party. Let $a$ be the entropy of one edge and $v>0$ the variance of its information $-\log p_j$ under those probabilities.

Each cut entropy is the sum of the entropies of the edges it severs. The minimum is $h=2a$. The four singleton cuts and two cuts separating adjacent pairs realize all six choices of two edges. In particular the two latter cuts cross. The remaining cut severs all four edges.

\begin{center}
\resizebox{.99\linewidth}{!}{%
\begin{tikzpicture}[x=1bp,y=1bp,font=\sffamily\footnotesize]
  \definecolor{rust}{HTML}{BD481B}
  \draw[muted!30] (141,6)--(141,112);
  \node[anchor=west,font=\sffamily\bfseries\small] at (0,124) {Four independent pairs};
  \node[anchor=west,font=\sffamily\bfseries\small] at (158,124) {Survival probability in the critical window};
  \draw[line width=3bp,sea] (30,94)--(98,94) (30,26)--(98,26);
  \draw[line width=3bp,rust] (30,94)--(30,26) (98,94)--(98,26);
  \draw[muted,densely dashed] (64,21)--(64,99) (24,60)--(104,60);
  \foreach \i/\a/\b in {1/30/94,2/98/94,3/98/26,4/30/26}{
    \node[fill=ink,circle,minimum size=16bp,inner sep=0pt,text=white,font=\sffamily\bfseries\footnotesize] at (\a,\b) {\i};}
  \node at (64,104) {$Z_1$}; \node at (116,60) {$Z_2$};
  \node at (64,14) {$Z_3$}; \node at (13,60) {$Z_4$};
  \begin{scope}[shift={(336,30)},x=25.6bp,y=78bp]
    \foreach \x in {-6,-4,-2,0,2,4}{
      \draw[muted!23,very thin] (\x,0)--(\x,1);
      \node[below,text=muted] at (\x,0) {$\x$};}
    \foreach \y in {0,0.25,0.5,0.75,1}{
      \draw[muted!23,very thin] (-6,\y)--(4,\y);
      \node[left,text=muted] at (-6,\y) {$\y$};}
    \draw[line width=1.6bp,sea,line join=round] plot coordinates {
    (-6.0000,0.9999350584) (-5.9375,0.9999211068) (-5.8750,0.9999043453) (-5.8125,0.9998842499)
    (-5.7500,0.9998602076) (-5.6875,0.9998315033) (-5.6250,0.9997973049) (-5.5625,0.9997566463)
    (-5.5000,0.9997084093) (-5.4375,0.9996513024) (-5.3750,0.9995838381) (-5.3125,0.9995043080)
    (-5.2500,0.9994107546) (-5.1875,0.9993009417) (-5.1250,0.9991723214) (-5.0625,0.9990219988)
    (-5.0000,0.9988466939) (-4.9375,0.9986427011) (-4.8750,0.9984058461) (-4.8125,0.9981314405)
    (-4.7500,0.9978142340) (-4.6875,0.9974483649) (-4.6250,0.9970273097) (-4.5625,0.9965438300)
    (-4.5000,0.9959899212) (-4.4375,0.9953567592) (-4.3750,0.9946346496) (-4.3125,0.9938129779)
    (-4.2500,0.9928801623) (-4.1875,0.9918236114) (-4.1250,0.9906296856) (-4.0625,0.9892836657)
    (-4.0000,0.9877697289) (-3.9375,0.9860709341) (-3.8750,0.9841692174) (-3.8125,0.9820454002)
    (-3.7500,0.9796792108) (-3.6875,0.9770493211) (-3.6250,0.9741334000) (-3.5625,0.9709081847)
    (-3.5000,0.9673495712) (-3.4375,0.9634327253) (-3.3750,0.9591322139) (-3.3125,0.9544221588)
    (-3.2500,0.9492764118) (-3.1875,0.9436687513) (-3.1250,0.9375731010) (-3.0625,0.9309637678)
    (-3.0000,0.9238156995) (-2.9375,0.9161047591) (-2.8750,0.9078080143) (-2.8125,0.8989040383)
    (-2.7500,0.8893732200) (-2.6875,0.8791980784) (-2.6250,0.8683635787) (-2.5625,0.8568574433)
    (-2.5000,0.8446704554) (-2.4375,0.8317967485) (-2.3750,0.8182340760) (-2.3125,0.8039840584)
    (-2.2500,0.7890523988) (-2.1875,0.7734490658) (-2.1250,0.7571884351) (-2.0625,0.7402893888)
    (-2.0000,0.7227753660) (-1.9375,0.7046743623) (-1.8750,0.6860188764) (-1.8125,0.6668458002)
    (-1.7500,0.6471962541) (-1.6875,0.6271153648) (-1.6250,0.6066519893) (-1.5625,0.5858583855)
    (-1.5000,0.5647898337) (-1.4375,0.5435042120) (-1.3750,0.5220615322) (-1.3125,0.5005234413)
    (-1.2500,0.4789526946) (-1.1875,0.4574126098) (-1.1250,0.4359665080) (-1.0625,0.4146771510)
    (-1.0000,0.3936061824) (-0.9375,0.3728135818) (-0.8750,0.3523571395) (-0.8125,0.3322919603)
    (-0.7500,0.3126700023) (-0.6875,0.2935396596) (-0.6250,0.2749453922) (-0.5625,0.2569274103)
    (-0.5000,0.2395214145) (-0.4375,0.2227583975) (-0.3750,0.2066645056) (-0.3125,0.1912609639)
    (-0.2500,0.1765640618) (-0.1875,0.1625851986) (-0.1250,0.1493309858) (-0.0625,0.1368034025)
    (0.0000,0.1250000000) (0.0625,0.1139141486) (0.1250,0.1035353236) (0.1875,0.0938494211)
    (0.2500,0.0848391003) (0.3125,0.0764841430) (0.3750,0.0687618254) (0.4375,0.0616472961)
    (0.5000,0.0551139523) (0.5625,0.0491338111) (0.6250,0.0436778685) (0.6875,0.0387164433)
    (0.7500,0.0342195007) (0.8125,0.0301569531) (0.8750,0.0264989348) (0.9375,0.0232160499)
    (1.0000,0.0202795908) (1.0625,0.0176617274) (1.1250,0.0153356668) (1.1875,0.0132757848)
    (1.2500,0.0114577284) (1.3125,0.0098584929) (1.3750,0.0084564733) (1.4375,0.0072314939)
    (1.5000,0.0061648164) (1.5625,0.0052391302) (1.6250,0.0044385269) (1.6875,0.0037484609)
    (1.7500,0.0031556989) (1.8125,0.0026482605) (1.8750,0.0022153516) (1.9375,0.0018472933)
    (2.0000,0.0015354468) (2.0625,0.0012721376) (2.1250,0.0010505785) (2.1875,0.0008647945)
    (2.2500,0.0007095490) (2.3125,0.0005802724) (2.3750,0.0004729952) (2.4375,0.0003842840)
    (2.5000,0.0003111815) (2.5625,0.0002511522) (2.6250,0.0002020307) (2.6875,0.0001619759)
    (2.7500,0.0001294293) (2.8125,0.0001030764) (2.8750,0.0000818137) (2.9375,0.0000647187)
    (3.0000,0.0000510231) (3.0625,0.0000400897) (3.1250,0.0000313923) (3.1875,0.0000244983)
    (3.2500,0.0000190532) (3.3125,0.0000147677) (3.3750,0.0000114070) (3.4375,0.0000087808)
    (3.5000,0.0000067361) (3.5625,0.0000051496) (3.6250,0.0000039233) (3.6875,0.0000029786)
    (3.7500,0.0000022536) (3.8125,0.0000016991) (3.8750,0.0000012766) (3.9375,0.0000009558)
    (4.0000,0.0000007131)
    };
    \fill[rust] (0,.125) circle[radius=2.5bp];
    \node[above right,text=rust] at (0,.125) {$1/8$ at zero};
  \end{scope}
  \node[muted] at (310,6) {Threshold $z$ in units of the edge standard deviation};
\end{tikzpicture}}
\end{center}

On the input vector the centered information operator of each cut acts as the sum of the centered edge information operators on the severed edges. An internal edge is pure and contributes zero. At the two ends of a severed edge the information operators have identical action in the Schmidt basis. Distinct edges are independent. Hence for independent $Z_1,\ldots,Z_4$ of law $\mathcal N(0,v)$, Theorem 5 gives
\[
                   Z=\min_{i<j}(Z_i+Z_j)=Z_{(1)}+Z_{(2)}
\]
where the order statistics are increasing. Deleting either of the two crossing constraints from this minimum changes the survival probability strictly at every finite threshold. There is an open event on which just that pair has sum below the threshold.

\panel{\textbf{At the central rank.} For any $\log r_n=2na+o(\sqrt n)$ the optimal squared approximation error tends to $1/8$. The supremum of squared overlaps with normalized tensors of partition rank at most $r_n$ tends to $7/8$.}

Indeed $Z\ge0$ if all four variables are positive, or exactly one is negative and its absolute value is smallest among the four. The probabilities are $1/16$ and $(4/16)(1/4)$, respectively. More generally the plotted survival curve, with $\varphi$ the standard normal density and $\overline\Phi$ its upper tail, is
\[
                 \Prob(Z\ge z)
                 =4\int_{\R}\varphi(x)
                    \overline\Phi\big(\max(x,z/\sqrt v-x)\big)^3\,\dd x .
\]
Condition on which variable is smallest and its standardized value $x$. All three others must exceed both $x$ and $z/\sqrt v-x$. This gives the integral directly.

\clearpage\renewcommand{\runningtopic}{Finite certificates}
\heading{19}{Computing the finite certificates}
For fixed format the finite tests use polynomially many arithmetic operations in $n$. We work in coordinates indexed by joint types.

\lead{Compression to joint types}
Simultaneous permutation invariants are constant on each joint type, so their space has dimension $\binom{n+D-1}{D-1}$ where $D=\prod_i d_i$. Since each extended $L_A$ is invariant, its contribution can be averaged over simultaneous permutations. If the invariant input lies in the low sum, averaging each summand gives a decomposition in the invariant space.

More explicitly a coefficient vector of $G^{\otimes n}e_w$ in \eqref{low} is an indicator of output words $y$ having a prescribed table of counts $m(w,y)$. Tensor it with a fixed complementary word $z$. Its symmetrization depends only on $m(w,z)$ and $m(w,y)$. At a joint type $m(y,z)$ the resulting common coefficient is the number of admissible $y$ for the fixed $w,z$, divided by the size of the orbit of $(y,z)$. Sum over triple tables $n_{abc}$ with the three specified two-coordinate projections. The numerator is
\[
                    \sum_{(n_{abc})}
                    \prod_{a,c}\frac{m(w,z)_{ac}!}{\prod_b n_{abc}!}.
\]
The number of tables is polynomial at fixed alphabet sizes. This gives an explicit rational matrix for membership. Orthogonal projection uses the diagonal inner product weighted by orbit sizes. For rational inputs and a threshold specified by its position among entropy levels, these are polynomial bit-size computations in $n$ and the coefficient bit size at fixed format, using exact rational elimination and determinant bounds. Comparing entropy levels amounts to comparing integers $\prod_j n_j^{n_j}$ with $0^0=1$. These bounds concern one degree $n$. The supremum in Theorem~1 ranges over all degrees.

\lead{Exact dimensions for four binary legs}
For four binary legs and $n\le6$, \texttt{high\_tests.py} uses central characters. A second calculation in \texttt{finite\_checks.py} uses highest weights and subgroup averages. The columns below give dimensions of the joint high intersection \emph{inside simultaneous invariants} at thresholds $n\Ent(j/n,1-j/n)$.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$n$ & $j=1$ & $j=2$ & $j=3$\\
\midrule
2&0& &\\
3&0& &\\
4&351&0&\\
5&3504&0&\\
6&20034&784&0\\
\bottomrule
\end{tabular}
\end{center}
At $n=3$ and $j=1$, in the 14-dimensional block with one occurrence of the symbol 1 on each leg, the commutator of two crossing high projections has rank two. For two independent entangled pairs $12$ and $34$, applying the singleton high tests and then the pair tests $12,13,14$ returns zero, whereas $13,12,14$ gives a nonzero vector. The joint intersection is zero. This is why \eqref{critical} required the estimate on angles after trimming and separation of thresholds.

\clearpage\renewcommand{\runningtopic}{Convex representation}
\heading{20}{One convex set for all tensor polynomials}
The existence proof has an algebraic consequence. Fix nonzero tensors $T_1,\ldots,T_m$ of one order over a characteristic-zero field. Write $g=\widetilde{\PR}$ and interpret polynomials with nonnegative integer coefficients using direct sum, grouped product and the one-dimensional unit. Write $T^u=\mathop{\boxtimes}_i T_i\pow{u_i}$ for $u\in\mathbb N^m$.

\panel{\textbf{Theorem 7 \enspace Convex representation.} There is a compact convex set $K_T\subseteq\R_{\ge0}^m$ such that for every such polynomial $P$,
\begin{equation}\label{convex}
                    g(P(T))=\min_{z\in K_T}P(e^{z_1},\ldots,e^{z_m}).
\end{equation}
The same set works for every polynomial, including inhomogeneous ones.}

\textbf{Proof.} Let $f(u)=\log g(T^u)$. By Section 9 this is superadditive, and by the power limit it is homogeneous under integer scaling. It is coordinatewise nondecreasing by contraction to a scalar. Adding a copy of $T_i$ increases $f$ by at most $\log R(T_i)$, where $R$ is ordinary tensor rank. Indeed, in the $n$th power expand the extra factor into at most $R(T_i)^n$ simple tensors. Thus $f$ extends by homogeneity and continuity to a concave homogeneous Lipschitz function on the nonnegative orthant.

Take $K_T$ to be the set of $0\le z_i\le\log R(T_i)$ with $z\cdot x\ge f(x)$ throughout that orthant. At an interior point a supporting supergradient exists, has these bounds by the increment estimates, and realizes equality by homogeneity. Compactness extends equality to the boundary. Hence $f(x)=\min_{K_T}z\cdot x$.

We also have, uniformly for integer $u$ in $[0,Cn]^m$ for each fixed $C$,
\[
             n^{-1}\log\PR(T^u)=f(u/n)+o(1).
\]
On each rational ray this follows from the power limit, rounding to whole multiples of a common denominator. The same increment bounds hold for $\log\PR(T^u)$ itself. A finite rational mesh and these bounds give uniformity.

Let $\Delta_l$ denote the probability simplex on $l$ labels. Write $P=\sum_{j=1}^l X^{u_j}$, repeating monomials according to coefficients. The zero polynomial is immediate. The $n$th power of its evaluation is a direct sum over words in $[l]^n$. Partition rank of a direct sum is within an order-dependent factor of the sum of partition ranks, uniformly in the number of blocks. Indeed $\GR$ adds exactly, since its zero locus is a Cartesian product, and Section 9 gives the comparison. Grouping words by type $p$ now yields
\[
 \log g(P(T))=\max_{p\in\Delta_l}
  \left(\Ent(p)+f\Big(\sum_j p_j u_j\Big)\right)
 =\min_{z\in K_T}\log\sum_j e^{z\cdot u_j}.
\]
The last equality uses compact convex minimax on the simplex and $K_T$ followed by the Gibbs formula. This proves \eqref{convex}. \fin

\lead{An immediate consequence}
For $P(X,Y)=X+Y$ the minimum of a sum is at least the sum of the two minima, so $g(T\oplus S)\ge g(T)+g(S)$. For one variable \eqref{convex} gives the exact identity $g(P(T))=P(g(T))$ since $P$ is nondecreasing on the positive axis.

\clearpage\renewcommand{\runningtopic}{Universal inequalities}
\heading{21}{A universal comparison test}
Ganz \paperref{Ga}, Theorem~5.1, tests universal inequalities for ordinary asymptotic tensor rank using a maximum over rows indexed by the left-hand terms. For asymptotic partition rank we minimize over geometric mixtures of rows indexed by the right-hand terms.

Let $P_1,\ldots,P_a,Q_1,\ldots,Q_b$ have nonnegative integer coefficients in $m$ variables and one common positive total degree, with each polynomial homogeneous and $a,b,m\ge1$. Let $u_i,v_j$ be nonnegative real weights. For $b$ rows of positive numbers $x_{ji}$ define
\[
       \mathcal M_x(P)=\min_{\theta\in\Delta_b}
       P\left(\prod_{j=1}^b x_{j1}^{\theta_j},\ldots,
                       \prod_{j=1}^b x_{jm}^{\theta_j}\right).
\]

\panel{\textbf{Theorem 8 \enspace Universal inequalities.} The inequality
\[
              \sum_i u_i\,g(P_i(T))\le\sum_j v_j\,g(Q_j(T))
\]
holds for all tuples of tensors of every common order over a characteristic-zero field if and only if the same inequality with $g(P(T))$ replaced by $\mathcal M_x(P)$ holds for every positive $b\times m$ matrix $x$. Every failure has a witness of order $b+1$ with binary entries.}

\textbf{From tensors to rows.} Given a violating tuple of nonzero tensors, select one minimizing point of $K_T$ for each $Q_j$ in \eqref{convex}. Replace $K_T$ by their convex hull. The right side stays fixed and the left side can only increase. Exponentiating the selected points gives the desired rows. If some tensors vanish, first substitute zero in those variables. The all-zero tuple gives equality by positive homogeneity. Returning to positive rows by filling these columns with a common small positive number preserves a strict violation by uniform continuity on the compact simplex.

\textbf{From rows to tensors.} First take positive integer entries. For variable $i$ place one independent identity pair of dimension $x_{ji}$ between a center and each leaf $j$. Group all central legs into one. This gives a binary tensor. Its mixed products are stars with dimensions $D_j=\prod_i x_{ji}^{w_i}$ for exponents $w_i$. Their partition rank is exactly $\min_j D_j$. The upper bound is the smallest leaf flattening. For the lower bound restrict the center to matching label tuples and the leaves to a common alphabet. This yields a diagonal of length $\min_jD_j$, whose partition rank equals its length by the diagonal theorem recalled in \paperref{CVZ}, Section~5.2.

Consequently $f(w)=\min_j\sum_i w_i\log x_{ji}$. The convex hull of the log rows represents this minimum. The type and minimax calculation of Section 20 therefore gives $g(P(T))=\mathcal M_x(P)$ for every polynomial. For arbitrary positive real rows, approximate a strict violation by positive rational rows and clear all denominators by the same factor. Homogeneity preserves the violation. \fin

The scalar test uses $bm$ positive variables and minimization over a simplex of dimension $b-1$. The bound on the order of a witness is independent of the dimensions of the original tuple.

\clearpage\renewcommand{\runningtopic}{References}
\heading{22}{Related work and references}
The limit question for multi-slice rank appears in \paperref{CVZ}, Section~5.2. Ordered symmetry projections enter the quantum functionals studied in \paperref{CVZ} and \paperref{BCFLN}. For crossing cuts, an ordered product can be nonzero even when the intersection is zero, as Section~19 demonstrates. The estimate \eqref{angle} controls the difference after separating the thresholds.

The approximation problem in arithmetic tensor geometry \paperref{O} motivates the treatment of cancellation. Theorems~2 and~3 permit arbitrary coefficients and every nontrivial bipartition. Restricted families exhibit the trade-offs in \paperref{ZRL}. The proof for exact powers uses characteristic zero. The approximation and smoothing theorems use complex Hilbert spaces.

\lead{References}
{\small\setlength{\parskip}{7pt}
\hypertarget{CVZ}{\textbf{[CVZ]}} M. Christandl, P. Vrana and J. Zuiddam. \href{https://arxiv.org/pdf/1709.07851}{\emph{Universal points in the asymptotic spectrum of tensors}}. J. Amer. Math. Soc. 36 (2023), 31--79. See especially Sections 5.2--5.3 in the preprint.

\hypertarget{B}{\textbf{[B]}} S. Barez. \href{https://hexagonmath.org/2612.01299v1}{\emph{Tensor semistability and asymptotic slice rank over arbitrary fields}}. Hexagon 2612.01299v1 (2026), Theorems A and B.

\hypertarget{BCFLN}{\textbf{[BCFLN]}} A. Botero, M. Christandl, T. C. Fraser, I. Leigh and H. Nieuwboer. \href{https://arxiv.org/abs/2604.18283}{\emph{On quantum functionals for higher-order tensors}}. arXiv:2604.18283v2 (2026).

\hypertarget{CY}{\textbf{[CY]}} Q. Chen and K. Ye. \href{https://arxiv.org/pdf/2605.04859}{\emph{Geometry of multilinear varieties over infinite fields and its applications}}. arXiv:2605.04859 (2026), Theorem 4.11. Used in Sections 9 and 20.

\hypertarget{KW}{\textbf{[KW]}} M. Keyl and R. F. Werner. \href{https://arxiv.org/abs/quant-ph/0102027}{\emph{Estimating the spectrum of a density operator}}. Phys. Rev. A 64 (2001), 052311.

\hypertarget{DF}{\textbf{[DF]}} L. Drescher and O. Fawzi. \href{https://arxiv.org/abs/1312.7642}{\emph{On simultaneous min-entropy smoothing}}. arXiv:1312.7642 (2013).

\hypertarget{Co}{\textbf{[Co]}} B. Collins. \href{https://arxiv.org/abs/2609.25726}{\emph{The failure of simultaneous quantum typicality}}. arXiv:2609.25726 (2026).

\hypertarget{N}{\textbf{[N]}} W. Nilsson. \href{https://certxiv.org/abs/certxiv:2612.00083v2}{\emph{Tree entanglement costs beyond the entropy rate}}. certXiv 2612.00083v2 (2026), Lemma 4.

\hypertarget{YG}{\textbf{[YG]}} R. Yan and T. Gan. \href{https://arxiv.org/abs/2612.27001}{\emph{Approximate slice rank at finite and infinite places}}. arXiv:2612.27001 (2026).

\hypertarget{ZRL}{\textbf{[ZRL]}} Z. Zhu, J. Ren and Q. Liu. \href{https://arxiv.org/abs/2612.31998}{\emph{Sharp two-cut trade-offs and three-cut separations for restricted partition rank}}. arXiv:2612.31998 (2026).

\hypertarget{LM}{\textbf{[LM]}} A. Lampert and G. Moshkovitz. \href{https://arxiv.org/pdf/2509.06294}{\emph{Slice rank and partition rank of the determinant}}. ITCS 2026, Article 90. Corollary~3.6 in the preprint.

\hypertarget{Fu}{\textbf{[Fu]}} W. Fulton. \href{https://www.cambridge.org/core/books/abs/young-tableaux/representation-theory/A55CC8329800BD5E7E65EF75B6DEAE5C}{\emph{Young Tableaux}}, Part II. Cambridge University Press (1997).

\hypertarget{Wa}{\textbf{[Wa]}} J. Watrous. \href{https://cs.uwaterloo.ca/~watrous/TQI/TQI.pdf}{\emph{The Theory of Quantum Information}}. Cambridge University Press (2018).

\hypertarget{Ga}{\textbf{[Ga]}} D. Ganz. \href{https://hexagonmath.org/2612.05887v1}{\emph{A finite test for universal inequalities of asymptotic tensor rank}}. Hexagon 2612.05887v1 (2026), Theorem 5.1.

\hypertarget{O}{\textbf{[O]}} OpenAI. \href{https://github.com/openai/math/tree/main/preprints/Arithmetic-tensor-geometry-December-11-2026}{\emph{Arithmetic tensor geometry}}. Preprint (11 December 2026).
}
\end{document}